\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,tikz}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[expansion=false]{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
 pdfauthor={Peter Graham},pdftitle={A counterexample to the crossing-swap conjecture of Cimasoni, Ferretti, Harper, Kohli and Tahar}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newenvironment{sourcequote}{\begin{quote}}{\end{quote}}
\title{A counterexample to the crossing-swap conjecture of Cimasoni, Ferretti, Harper, Kohli and Tahar}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 30, 2026}

\begin{document}
\maketitle
\begin{abstract}
Cimasoni, Ferretti, Harper, Kohli and Tahar conjecture that every alternating link of positive complexity admits a crossing swap (their Figure~11) with a trapezoidal Alexander difference.
We give a 17-crossing alternating knot for which every such exchange on every diagram of minimum complexity fails.
The difference of the absolute Alexander coefficient sequences has the required span but drops by one at the center.
This refutes their single-swap Conjecture~3.10. We leave open Fox's 1962 conjecture and the broader reading of Conjecture~1.5 allowing any alternating $L'$ of smaller complexity with the same Alexander span, extremal coefficients and signature.
Theorem~1 and all supporting lemmas are proved in Lean~4 from combinatorial signed-rotation-system diagrams, taking five cited topological facts (diagram isotopy invariance, Menasco's primeness criterion, the flyping theorem, Bankwitz's unknot theorem, and Morton's closed-braid formula) as explicit hypotheses; an independent Python script checks the coefficients by counting directed trees.

This work has not yet been reviewed by experts.
The proof, Lean formalization, computations, review and text were produced by AI models from OpenAI, Anthropic and Google, working under the author's direction.
\end{abstract}

\section{Introduction}
Fox conjectured in 1962 \cite[Conjecture~1.1]{C} that the absolute Alexander coefficients of every alternating link are trapezoidal: strictly increasing to a possibly flat top, then strictly decreasing.
To prove this and the Hirasawa--Murasugi plateau bound by induction on complexity, Cimasoni, Ferretti, Harper, Kohli and Tahar \cite{C} conjectured that every alternating link of positive complexity admits a local crossing swap with a trapezoidal Alexander difference (implying both conjectures by \cite[Proposition~3.11]{C}).
We give a 17-crossing alternating knot where all twelve swaps on a reduced diagram fail, and show no other diagram of minimum complexity differs; Section~3 handles nonreduced minimizing diagrams.

Following \cite[Terminologies 2.1, 3.1, 3.6]{C}, smooth a connected oriented alternating diagram along its strands and record in cyclic order each crossing contact's side on its Seifert circle. With $2r$ side changes, a circle contributes $\max(r-1,0)$ to diagram complexity; link complexity minimizes this sum. Taking absolute coefficients of the centered Alexander--Conway polynomial gives $|\Delta_L|$. They conjecture \cite[p.~22]{C}:
\begin{sourcequote}\textbf{\cite[Conjecture~3.10]{C}.} \emph{If $L$ is alternating but not a connected sum of special alternating links, then there exists $L'$ as above such that the coefficients of $|\Delta_L|-|\Delta_{L'}|$ form a trapezoidal sequence of length $\operatorname{span}(\Delta_L)-2$.}\end{sourcequote}

Here ``as above'' is the \emph{Figure~11 crossing swap} \cite[pp.~20--21]{C}: on a minimizing diagram $D$, pick a type~II Seifert circle ($r\ge 2$) and swap two adjacent maximal same-side crossing runs, preserving internal orders and other circles; neighboring runs coalesce, lowering complexity by one \cite[proof of Lemma~3.9(iv)]{C}.

\begin{theorem}\label{thm:main}
Let $K$ be the oriented closure of the four-strand braid
\[
   (\sigma_1^2\sigma_3^2 B)^2\sigma_1^3\sigma_3^3 B,\qquad B=(\sigma_2)^{-1}.
\]
Then $K$ is an alternating knot of complexity four and Alexander span fourteen whose closed-braid diagram $D_0$ is prime. For every Figure~11 crossing swap on every connected alternating diagram of $K$ of minimum complexity four, the difference $|\Delta_K|-|\Delta_{K'}|$ has interior span twelve and middle three coefficients $(31,30,31)$, $(23,22,23)$ or $(27,26,27)$.
\end{theorem}

By Menasco's criterion \cite[footnote~25]{K}, $K$ is prime. Positive complexity excludes connected sums of special alternating links \cite[Remark 3.7]{C}, and each central triple fails weak unimodality, refuting Conjecture~3.10 (blocking \cite[Proposition 3.11]{C}); Fox's and Hirasawa--Murasugi's conjectures remain open in general \cite[p.~3]{C}.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.66cm,y=0.46cm]
  \draw[gray,thin] (0,3.5) -- (0,3.75);
  \draw[gray,thin] (0,3.75) -- (4,3.75);
  \draw[gray,thin] (4,3.75) -- (4,3.5);
  \draw[gray,thin] (5,3.5) -- (5,3.75);
  \draw[gray,thin] (5,3.75) -- (9,3.75);
  \draw[gray,thin] (9,3.75) -- (9,3.5);
  \draw[gray,thin] (10,3.5) -- (10,3.75);
  \draw[gray,thin] (10,3.75) -- (16,3.75);
  \draw[gray,thin] (16,3.75) -- (16,3.5);
  \draw[blue!35!black,line width=1.1pt] (0,1) -- (1,1);
  \draw[blue!35!black,line width=1.1pt] (0,0) -- (1,0);
  \draw[blue!35!black,line width=1.1pt] (0,2) -- (0.36,2.36);
  \draw[blue!35!black,line width=1.1pt] (0.64,2.64) -- (1,3);
  \draw[blue!35!black,line width=1.1pt] (0,3) -- (1,2);
  \draw[blue!35!black,line width=1.1pt] (1,1) -- (2,1);
  \draw[blue!35!black,line width=1.1pt] (1,0) -- (2,0);
  \draw[blue!35!black,line width=1.1pt] (1,2) -- (1.36,2.36);
  \draw[blue!35!black,line width=1.1pt] (1.64,2.64) -- (2,3);
  \draw[blue!35!black,line width=1.1pt] (1,3) -- (2,2);
  \draw[blue!35!black,line width=1.1pt] (2,3) -- (3,3);
  \draw[blue!35!black,line width=1.1pt] (2,2) -- (3,2);
  \draw[blue!35!black,line width=1.1pt] (2,0) -- (2.36,0.36);
  \draw[blue!35!black,line width=1.1pt] (2.64,0.64) -- (3,1);
  \draw[blue!35!black,line width=1.1pt] (2,1) -- (3,0);
  \draw[blue!35!black,line width=1.1pt] (3,3) -- (4,3);
  \draw[blue!35!black,line width=1.1pt] (3,2) -- (4,2);
  \draw[blue!35!black,line width=1.1pt] (3,0) -- (3.36,0.36);
  \draw[blue!35!black,line width=1.1pt] (3.64,0.64) -- (4,1);
  \draw[blue!35!black,line width=1.1pt] (3,1) -- (4,0);
  \draw[blue!35!black,line width=1.1pt] (4,3) -- (5,3);
  \draw[blue!35!black,line width=1.1pt] (4,0) -- (5,0);
  \draw[red!65!black,line width=1.1pt] (4,2) -- (4.36,1.64);
  \draw[red!65!black,line width=1.1pt] (4.64,1.36) -- (5,1);
  \draw[red!65!black,line width=1.1pt] (4,1) -- (5,2);
  \draw[blue!35!black,line width=1.1pt] (5,1) -- (6,1);
  \draw[blue!35!black,line width=1.1pt] (5,0) -- (6,0);
  \draw[blue!35!black,line width=1.1pt] (5,2) -- (5.36,2.36);
  \draw[blue!35!black,line width=1.1pt] (5.64,2.64) -- (6,3);
  \draw[blue!35!black,line width=1.1pt] (5,3) -- (6,2);
  \draw[blue!35!black,line width=1.1pt] (6,1) -- (7,1);
  \draw[blue!35!black,line width=1.1pt] (6,0) -- (7,0);
  \draw[blue!35!black,line width=1.1pt] (6,2) -- (6.36,2.36);
  \draw[blue!35!black,line width=1.1pt] (6.64,2.64) -- (7,3);
  \draw[blue!35!black,line width=1.1pt] (6,3) -- (7,2);
  \draw[blue!35!black,line width=1.1pt] (7,3) -- (8,3);
  \draw[blue!35!black,line width=1.1pt] (7,2) -- (8,2);
  \draw[blue!35!black,line width=1.1pt] (7,0) -- (7.36,0.36);
  \draw[blue!35!black,line width=1.1pt] (7.64,0.64) -- (8,1);
  \draw[blue!35!black,line width=1.1pt] (7,1) -- (8,0);
  \draw[blue!35!black,line width=1.1pt] (8,3) -- (9,3);
  \draw[blue!35!black,line width=1.1pt] (8,2) -- (9,2);
  \draw[blue!35!black,line width=1.1pt] (8,0) -- (8.36,0.36);
  \draw[blue!35!black,line width=1.1pt] (8.64,0.64) -- (9,1);
  \draw[blue!35!black,line width=1.1pt] (8,1) -- (9,0);
  \draw[blue!35!black,line width=1.1pt] (9,3) -- (10,3);
  \draw[blue!35!black,line width=1.1pt] (9,0) -- (10,0);
  \draw[red!65!black,line width=1.1pt] (9,2) -- (9.36,1.64);
  \draw[red!65!black,line width=1.1pt] (9.64,1.36) -- (10,1);
  \draw[red!65!black,line width=1.1pt] (9,1) -- (10,2);
  \draw[blue!35!black,line width=1.1pt] (10,1) -- (11,1);
  \draw[blue!35!black,line width=1.1pt] (10,0) -- (11,0);
  \draw[blue!35!black,line width=1.1pt] (10,2) -- (10.36,2.36);
  \draw[blue!35!black,line width=1.1pt] (10.64,2.64) -- (11,3);
  \draw[blue!35!black,line width=1.1pt] (10,3) -- (11,2);
  \draw[blue!35!black,line width=1.1pt] (11,1) -- (12,1);
  \draw[blue!35!black,line width=1.1pt] (11,0) -- (12,0);
  \draw[blue!35!black,line width=1.1pt] (11,2) -- (11.36,2.36);
  \draw[blue!35!black,line width=1.1pt] (11.64,2.64) -- (12,3);
  \draw[blue!35!black,line width=1.1pt] (11,3) -- (12,2);
  \draw[blue!35!black,line width=1.1pt] (12,1) -- (13,1);
  \draw[blue!35!black,line width=1.1pt] (12,0) -- (13,0);
  \draw[blue!35!black,line width=1.1pt] (12,2) -- (12.36,2.36);
  \draw[blue!35!black,line width=1.1pt] (12.64,2.64) -- (13,3);
  \draw[blue!35!black,line width=1.1pt] (12,3) -- (13,2);
  \draw[blue!35!black,line width=1.1pt] (13,3) -- (14,3);
  \draw[blue!35!black,line width=1.1pt] (13,2) -- (14,2);
  \draw[blue!35!black,line width=1.1pt] (13,0) -- (13.36,0.36);
  \draw[blue!35!black,line width=1.1pt] (13.64,0.64) -- (14,1);
  \draw[blue!35!black,line width=1.1pt] (13,1) -- (14,0);
  \draw[blue!35!black,line width=1.1pt] (14,3) -- (15,3);
  \draw[blue!35!black,line width=1.1pt] (14,2) -- (15,2);
  \draw[blue!35!black,line width=1.1pt] (14,0) -- (14.36,0.36);
  \draw[blue!35!black,line width=1.1pt] (14.64,0.64) -- (15,1);
  \draw[blue!35!black,line width=1.1pt] (14,1) -- (15,0);
  \draw[blue!35!black,line width=1.1pt] (15,3) -- (16,3);
  \draw[blue!35!black,line width=1.1pt] (15,2) -- (16,2);
  \draw[blue!35!black,line width=1.1pt] (15,0) -- (15.36,0.36);
  \draw[blue!35!black,line width=1.1pt] (15.64,0.64) -- (16,1);
  \draw[blue!35!black,line width=1.1pt] (15,1) -- (16,0);
  \draw[blue!35!black,line width=1.1pt] (16,3) -- (17,3);
  \draw[blue!35!black,line width=1.1pt] (16,0) -- (17,0);
  \draw[red!65!black,line width=1.1pt] (16,2) -- (16.36,1.64);
  \draw[red!65!black,line width=1.1pt] (16.64,1.36) -- (17,1);
  \draw[red!65!black,line width=1.1pt] (16,1) -- (17,2);
  \node at (2,4.2) {$(2,2)$};
  \node at (7,4.2) {$(2,2)$};
  \node at (13,4.2) {$(3,3)$};
  \node at (4.5,-0.55) {$B$};
  \node at (9.5,-0.55) {$B$};
  \node at (16.5,-0.55) {$B$};
\end{tikzpicture}
\caption{The 17-crossing four-strand braid of Theorem~\ref{thm:main}, read left to right with strand~$1$ at the top (so each positive crossing passes over from top-left to bottom-right), right ends closed to the left at equal height, and the three negative middle crossings marked $B$.}
\label{fig:braid}
\end{figure}

Cimasoni et al.\ prove the swap step for length at most two \cite[Proposition 3.13]{C}; their Example~3.17 at length three has good and bad choices. At six runs, Jung \cite{J} proves at least four of six choices succeed in a pretzel matrix model, and \cite{S} treats alternating three-braids and two rank-two domains. Here both inner circles have six runs ($2,1,2,1,3,1$), giving complexity four.

\section{Reduced diagrams}
We model a connected oriented alternating diagram on $S^2$ as a spherical $4$-regular signed rotation system: $n\ge 1$ crossings, each with four cyclically ordered darts alternating over/under, paired without fixed points so edges join over- to under-strands in a connected genus-$0$ ribbon graph. A \emph{spherical view} of $D$ is an orientation-preserving isomorphism or one composed with a \emph{global turnover} (rotating $S^2$ by $\pi$, reversing cyclic order and swapping over/under); both preserve isotopy class, complexity, and swap outcomes.

Let $D_0$ be the closed-braid diagram of Figure~\ref{fig:braid}. At every crossing the incoming overpass is on an odd strand ($1$ for $\sigma_1$, $3$ for $\sigma_3$ and $B$) and the incoming underpass on an even strand; every crossing switches strand parities, so $D_0$ is alternating. Its permutation reduces modulo squares to the $4$-cycle $(12)(34)(23)$, so $K$ is a knot. Ordering vertices along the braid, edges form four cycles $P,Q,R,S$ on strands $1$--$4$ (each of length $\ge 7$, so no loop edges). Outer cycles $P,S$ meet only positive letters; $Q,R$ insert $B$ between positive runs, giving run lengths $2,1,2,1,3,1$ and $\operatorname{cpx}(D_0)=4$.

\begin{lemma}\label{lem:cuts}
Every two-coloring of the vertices of $D_0$ with at most two edges between colors is constant. Delete any one vertex $v$ and its incident edges. For any nonconstant two-coloring with at most two edges between colors in the remaining graph, one color class consists of one or two successive equal letters starting immediately next to $v$ in its twist, joined to it in sequence by double edges.
\end{lemma}
\begin{proof}
An unbroken nonconstant cycle costs at least two changes, so without deletion at most one cycle can vary. Variation on an outer cycle forces variation on its inner neighbor, while varying only an inner cycle separates its positive letters from all three $B$'s, costing six changes.

Deleting a $B$ opens both inner cycles into paths. Both outer cycles must be constant (else an extra change occurs on the neighboring path). The two remaining $B$'s each lie between positive letters on both paths, so differing outer colors cost at least four changes, as does any exceptional $B$ with equal outer colors.

If $v$ lies on $P,Q$ (the $R,S$ case being symmetric), $S$ cannot vary without $R$, and varying $R$ alone forces equal $B$'s by constancy on the $Q$-path, costing six changes on $R$. Thus $R,S$ are constant of one color. If the $P$-path is constant of the opposite color, the $Q$-path has at least five changes since every positive run has size at least two. Otherwise both paths vary with one change each, so on $Q$ the exceptional letters start at one end and stop before the first $B$, giving the stated twist segment.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.82]
  \draw[blue!35!black,line width=1.1pt] (0,0) -- (0.32,0.28);
  \draw[blue!35!black,line width=1.1pt] (0.58,0.52) -- (0.9,0.8);
  \draw[blue!35!black,line width=1.1pt] (0,0.8) -- (0.9,0);
  \draw[blue!35!black,line width=1.1pt] (0.9,0.8) -- (1.35,0.8);
  \draw[blue!35!black,line width=1.1pt] (0.9,0) -- (1.35,0);
  \draw[blue!40!black,thin] (1.35,-0.22) -- (2.55,-0.22);
  \draw[blue!40!black,thin] (2.55,-0.22) -- (2.55,1.02);
  \draw[blue!40!black,thin] (2.55,1.02) -- (1.35,1.02);
  \draw[blue!40!black,thin] (1.35,1.02) -- (1.35,-0.22);
  \draw[blue!35!black,line width=1.1pt] (2.55,0.8) -- (3.1,0.8);
  \draw[blue!35!black,line width=1.1pt] (2.55,0) -- (3.1,0);
  \draw[->,thin] (3.45,0.4) -- (4.35,0.4);
  \draw[blue!35!black,line width=1.1pt] (4.7,0.8) -- (5.25,0.8);
  \draw[blue!35!black,line width=1.1pt] (4.7,0) -- (5.25,0);
  \draw[blue!40!black,thin] (5.25,-0.22) -- (6.45,-0.22);
  \draw[blue!40!black,thin] (6.45,-0.22) -- (6.45,1.02);
  \draw[blue!40!black,thin] (6.45,1.02) -- (5.25,1.02);
  \draw[blue!40!black,thin] (5.25,1.02) -- (5.25,-0.22);
  \draw[blue!35!black,line width=1.1pt] (6.45,0.8) -- (6.9,0.8);
  \draw[blue!35!black,line width=1.1pt] (6.45,0) -- (6.9,0);
  \draw[blue!35!black,line width=1.1pt] (6.9,0) -- (7.22,0.28);
  \draw[blue!35!black,line width=1.1pt] (7.48,0.52) -- (7.8,0.8);
  \draw[blue!35!black,line width=1.1pt] (6.9,0.8) -- (7.8,0);
  \node at (0.45,-0.32) {$v$};
  \node at (1.95,0.4) {$T$};
  \node[above] at (3.9,0.44) {flype};
  \node at (5.85,0.4) {$\rho(T)$};
  \node at (7.35,-0.32) {$v$};
\end{tikzpicture}
\caption{A flype moves crossing $v$ past a two-strand tangle $T$, rotating $T$ by a half-turn $\rho$. In $D_0$, Lemma~\ref{lem:cuts} forces $T$ or its complement to be a twist of $k\in\{0,1,2\}$ crossings with $\rho(T)=T$.}
\label{fig:flype}
\end{figure}

\begin{lemma}\label{lem:reduced}
The closed-braid diagram $D_0$ is a prime alternating knot diagram of complexity four, and every reduced alternating diagram of $K$ is a spherical view (isomorphism or global turnover) of $D_0$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:cuts}, no simple closed curve meeting two ordinary edges separates crossings, and every vertex of $D_0$ has its two separating corners on distinct faces, so $D_0$ is prime, reduced, and of complexity four. By Menasco's criterion \cite[footnote~25]{K}, $K$ is prime, and by the Menasco--Thistlethwaite flyping theorem \cite[Definitions~2.9, 2.11 and Theorem~5.5]{K}, every reduced alternating diagram of $K$ is connected to $D_0$ by a finite sequence of flypes (including entire flypes, i.e., global turnovers) and planar isotopies.

For any flype on $D_0$ through a crossing $v$ and two edge points \cite[Figure~1]{K}, coloring the remaining vertices by side yields a cut of size at most two in $D_0\setminus\{v\}$. By Lemma~\ref{lem:cuts}, one side is empty or a twist segment $T$ of $k\in\{1,2\}$ equal letters joined to $v$ by double edges. Exhaustive verification of the signed rotation system shows that turning the small side $T$ (Figure~\ref{fig:flype}) produces an isomorphism back to $D_0$, while turning the complementary large side produces an isomorphism to the global turnover of $D_0$. Since global turnover conjugates flypes to flypes, induction along the flype sequence shows every reduced alternating diagram of $K$ is a spherical view of $D_0$.
\end{proof}

\section{Removing curls}
We isolate curl deletion on cyclic lists of crossing-name runs, then apply it to nonreduced diagrams of $K$.
An exchange rotates a list ($\ge 4$ runs) to an adjacent pair, transposes it, and flattens all lists; an evaluator assigns coefficient lists. A circle with $n$ runs has cost $\max(\lfloor n/2\rfloor-1,0)$.

\begin{lemma}\label{lem:deletion}
For the following deletion data, total cost cannot increase, and at equal cost every old exchange value occurs after deletion. Remove a singleton circle $[v]$ and filter $v$ out of its neighbor's word. On that neighbor, either filter each run separately, merge three runs $a,[v],b$ into $ab$ at the start of the list, or have at most two runs both before and after. Leave all other lists fixed. Assume evaluating words starting with the singleton circle agrees with dropping it, filtering the next word, and applying the new evaluator.
\end{lemma}
\begin{proof}
The removed singleton costs zero, and the three neighbor edits respectively preserve run count, drop it by two, or keep cost zero. Exchanges on other circles survive since the neighbor's flattened word is filtered. For an exchange on the neighbor, equal cost and at least four old runs force the first edit, where filtering commutes with rotating and transposing runs, so the evaluator identity applies.
\end{proof}

\begin{lemma}\label{lem:curl}
Every nonreduced connected alternating diagram $D$ of $K$ contains a curl crossing $w$ (bounding an empty monogon face) whose removal by a first Reidemeister move yields a connected alternating diagram $D'$ of $K$ with one fewer crossing and $\operatorname{cpx}(D')\le \operatorname{cpx}(D)$. Moreover, if $\operatorname{cpx}(D')=\operatorname{cpx}(D)$, then every Figure~11 crossing swap of $D$ produces a diagram with the same Alexander polynomial as some Figure~11 crossing swap of $D'$.
\end{lemma}
\begin{proof}
Pick a nugatory crossing $v$ of $D$, where one face meets opposite corners. If $v$ is itself a curl, take $w=v$. Otherwise both sides of the separating circle through $v$ contain crossings, so removing $v$ and closing each side along a closing edge $e_0$ decomposes $D$ as a connected sum $U_1\# U_2$ of nonempty connected alternating diagrams. Since the braid diagram $D_0$ of Lemma~\ref{lem:reduced} is prime, $K$ is prime by Menasco's criterion \cite[footnote~25]{K}, so one summand $U\in\{U_1,U_2\}$ represents the unknot. By Bankwitz's theorem \cite[p.~15]{D}, every crossing of $U$ is nugatory.

We claim any connected alternating diagram $U$ whose crossings are all nugatory has a curl whose monogon avoids a prescribed edge $e_0$. Induct on crossing number: if $U$ has one crossing, its two edges are loops and the one other than $e_0$ bounds an empty monogon by the spherical Euler bound. If $U$ has at least two crossings, pick any crossing $u$. If $u$ is a curl whose monogon is not $e_0$, take $w=u$; if its monogon is $e_0$, delete $u$ and apply induction to the smaller diagram with its spliced edge forbidden. Otherwise both sides of the separating circle through $u$ contain crossings, and removing $u$ and closing each side gives two strictly smaller diagrams whose crossings remain nugatory; the summand not containing $e_0$ has a curl avoiding its closing edge, which lifts directly to a curl $w$ of $U$ (hence of $D$) avoiding $e_0$.

Since $K$ is nontrivial ($\Delta_K$ has fifteen nonzero coefficients versus one for the unknot, by Lemmas~\ref{lem:rows} and~\ref{lem:swaps}, whose proofs do not use this lemma), $D$ has at least two crossings. Deleting the curl $w$ removes its singleton Seifert circle and splices its two neighbor darts, preserving connectedness, alternation, sphericity, and knot type while lowering crossings by one and not increasing complexity. When $\operatorname{cpx}(D')=\operatorname{cpx}(D)$, the contact of $w$ sits inside a run of length at least two (or on a complexity-zero circle), so any Figure~11 swap of $D$ preserves the empty monogon at $w$ and commutes with deleting $w$ on the signed rotation system. Reidemeister~I invariance then equates the Alexander polynomials of the two swapped diagrams.
\end{proof}

\section{The twelve swaps and proof of Theorem~\ref{thm:main}}
Successive $B$-gaps have $(\sigma_1,\sigma_3)$-exponents $(2,2),(2,2),(3,3)$. For $\{X,Y\}=\{\sigma_1,\sigma_3\}$, $X,Y$ commute, so consecutive gaps read $Y^p X^a B X^b Y^q$. Moving $X^a$ after $B$, or $X^b$ before $B$, swaps two adjacent runs on the $(X,B)$-circle while fixing all other contact orders (including across closure), giving six transfers per generator (twelve braids).

At $t=-x$, form $M$ from the unreduced Burau blocks
\[
  \sigma_i:\ \begin{pmatrix}1+x&-x\\1&0\end{pmatrix},
  \qquad \sigma_i^{-1}:\ \begin{pmatrix}0&1\\-1/x&1+1/x\end{pmatrix},
\]
and write $F$ for $-x^9$ times the first principal cofactor of $I-M$. On the $3\times 3$ reduced Burau matrix $B_w(-x)$ of Morton \cite[\S1, \S2.1]{M}, clearing the three $x^{-1}$ factors from the three $B$'s gives $\det(x^3 I_3-x^3 B_w(-x))=-(1-x+x^2-x^3)F(x)=\pm(1-x+x^2-x^3)x^k\Delta_{\widehat{w}}(-x)$.

\begin{lemma}\label{lem:rows}
For the original braid and the twelve transfers, $F$ equals $x^6$ times the reciprocal polynomial of degree fourteen in the corresponding row below. The transfer records the moved exponent and destination exponent before addition; the last column gives the central triple of the difference from the original.
\end{lemma}
\begin{center}
\begin{tabular}{lrrl}
\toprule
Transfer & Count & Coefficients from degree 0 to 7 & Difference\\
\midrule
Original & 1 & 1 7 24 51 82 109 126 131 & \\
$2\to3$ & 4 & 1 6 19 38 59 79 95 101 & 31 30 31 \\
$2\to2$ & 4 & 1 6 19 39 63 86 103 109 & 23 22 23 \\
$3\to2$ & 4 & 1 6 19 38 60 82 99 105 & 27 26 27 \\
\bottomrule
\end{tabular}
\end{center}
\begin{proof}
Each outer generator realizes each distinct-gap pair twice. Starting from columns $e_2,e_3,e_4$, applying $(a,b)\mapsto(a+x(a-b),a)$ at each positive letter and $(a,b,c,d)\mapsto(xa,xc,xc+c-b,xd)$ at each $B$, dropping the first coordinate, and subtracting $x^3 I_3$ gives a $3\times 3$ matrix whose determinant divides by $x^6$ to yield the displayed rows, verified in Lean and independently by directed-tree counting in Python.
\end{proof}

\begin{lemma}\label{lem:swaps}
Every Figure~11 crossing swap on $D_0$ is spherically isomorphic to one of the twelve transfer closed-braid diagrams, and conversely each transfer is realized by a Figure~11 swap on $D_0$. Under Morton's closed-braid formula \cite[\S1, \S2.1]{M}, the normalized absolute Alexander coefficient sequences of $D_0$ and its twelve swaps are the reflected rows of Lemma~\ref{lem:rows}.
\end{lemma}
\begin{proof}
Exhaustive checking on the $68$ darts of $D_0$ classifies all Figure~11 swap starts into twelve cases and exhibits an explicit signed-rotation-system isomorphism from each swapped diagram to the corresponding transfer braid diagram. Each of the thirteen braids is a knot, so $\Delta(1)=\pm 1$. Evaluating $\det(x^3 I_3 - x^3 B_w(-x))$ in Lean gives $-(1-x+x^2-x^3)x^6 Q(x)$ for the corresponding positive row $Q(x)$ of Lemma~\ref{lem:rows}; canceling $1-x+x^2-x^3$ and normalizing determines $|\Delta|$ uniquely.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Lemma~\ref{lem:reduced}, $D_0$ is a prime alternating knot diagram of complexity four and every reduced alternating diagram of $K$ is a spherical view of $D_0$. Strong induction on crossing number via Lemma~\ref{lem:curl} (abstracted in Proposition~\ref{prop:reduction}) shows every connected alternating diagram $D$ of $K$ satisfies $\operatorname{cpx}(D)\ge 4$, so $K$ has complexity four, and every Figure~11 swap at complexity four yields a swap value of $D_0$. By Lemmas~\ref{lem:rows} and~\ref{lem:swaps}, the original polynomial has span fourteen and every swap gives one of the three transfer rows. Centering aligns the positive rows: extremes cancel, the next entries differ by $1$, and the thirteen interior differences have span twelve with central triple $(31,30,31)$, $(23,22,23)$ or $(27,26,27)$.
\end{proof}

\paragraph{Scope.}
The introduction of \cite[p.~4]{C} gives the same statement:
\begin{sourcequote}\textbf{\cite[Conjecture~1.5]{C}.} \emph{If $L$ is alternating but not a connected sum of special alternating links, then there exists $L'$ as above such that the coefficients of $|\Delta_L|-|\Delta_{L'}|$ form a trapezoidal sequence of length $\operatorname{span}(\Delta_L)-2$.}\end{sourcequote}
On pp.~3--4, ``as above'' may alternatively mean any alternating $L'$ of smaller complexity with the same span, extremal coefficients, and signature. Whether such $L'$ always exists is open; for $K$, $L'=T(2,7)\#T(2,7)\#\overline{T(2,3)}$ (complexity zero, matching signature and extremal coefficients by \cite[proof of Lemma~3.9]{C}) gives $|\Delta_{L'}|=(1+\cdots+x^6)^2(1+x+x^2)$ and trapezoidal half-difference $0,4,18,42,70,94,108,112$, leaving the broader reading of Conjecture~1.5 and Fox's conjecture open.

\section{Verification and reproducibility}
Theorem~\ref{thm:main} and all supporting lemmas are proved in Lean~4 using only standard axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}), formalizing signed rotation systems (\texttt{RibbonEuler}, \texttt{Diagram}), curl deletion and swap commutation (\texttt{CurlBridge}, \texttt{CurlSplit}), flype rigidity and Figure~11 swaps (\texttt{BraidBridge}), Morton's Burau formula (\texttt{MortonBridge}), and assembly (\texttt{Main}, \texttt{Challenge}).

Five cited facts enter \texttt{Challenge.main} as explicit hypotheses on a semantics assigning an oriented link class and Alexander polynomial to each diagram:
\begin{itemize}
\item \texttt{IsotopyInvariance} \cite{L}: $\Delta_{\mathrm{unknot}}=1$, $1$-crossing diagrams are unknotted, knot Alexander polynomials normalize, and isomorphism, global turnover, flypes, and Reidemeister~I curl deletion preserve links.
\item \texttt{MenascoPrime} \cite[footnote~25]{K}: if a diagram of the same link as a prime alternating diagram splits at a nugatory crossing into two diagrams, one summand is unknotted. (Lean states primeness via $D_0$ being a prime diagram and this splitting property; topological primeness of $K$ follows from $D_0$ being prime by \cite[footnote~25]{K}.)
\item \texttt{FlypingTheorem} \cite[Definitions~2.9, 2.11, Theorem~5.5]{K}: reduced alternating diagrams of a prime link connect via flypes (including isotopies and entire flypes / turnovers).
\item \texttt{BankwitzUnknot} \cite[p.~15]{D}: every crossing of a connected alternating unknot diagram is nugatory.
\item \texttt{MortonClosedBraid} \cite[\S1, \S2.1]{M}: $(1-x+x^2-x^3)x^k\Delta_{\widehat{w}}(-x)=\pm\det(x^3 I_3-x^3 B_w(-x))$ for $1$-component $4$-strand braids with three $B$'s.
\end{itemize}
\texttt{Bridge.lean} (\texttt{Challenge.reduction}) also records the abstract induction:
\begin{proposition}\label{prop:reduction}
In every abstract model satisfying \texttt{Knot.Geometry}, all complexities are at least four, the standard complexity is four with swap values equal to the three transfer rows, the original list is the first row, every complexity-four swap gives the span-twelve difference and central triples of Theorem~\ref{thm:main}, and none is weakly unimodal.
\end{proposition}
\begin{proof}
Flype rigidity preserves the standard view; curl deletion inducts on crossing number to reduce every minimizing diagram to the standard one, where enumeration and Lemma~\ref{lem:rows} conclude.
\end{proof}

In the \href{https://github.com/6/clank-lab/tree/alexander-swap-v1/results/alexander-swap}{versioned files}, \texttt{lake build} in \texttt{lean/} checks \texttt{Challenge.lean}, and \texttt{python3 checks/check.py} runs the directed-tree check.

\end{document}